\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,graphicx,xcolor}
\definecolor{ink}{HTML}{153450}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{944318}
\newcommand{\authorname}{Giulio Chessa}
\newcommand{\worktitle}{Hidden permutations and free copies in the asymptotic spectrum of tensors}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
  pdfauthor={\authorname},pdftitle={\worktitle},
  pdfsubject={Spectral prices of hidden permutations and free copies},
  pdfkeywords={asymptotic spectrum, tensors, spectral extensions, geodesic convexity}]{hyperref}
\calclayout
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\Sym}{\mathfrak S}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\Delta}
\newcommand{\Tw}{\mathcal T}
\newcommand{\wt}{W(S)}
\newcommand{\tauD}{\tau_{S,D}}
\newcommand{\rd}{r_{\rm ext}}
\newcommand{\eps}{\varepsilon}
\newcommand{\restr}{\preceq}
\newcommand{\tp}{\mathsf T}
\newcommand{\unit}{\mathbf 1}

\makeatletter
\renewcommand{\@settitle}{\begin{center}
 \fontsize{16}{19}\selectfont\bfseries\color{ink}\@title
 \end{center}}
\renewcommand{\@setauthors}{\begin{center}
 \large\normalfont\authors
 \end{center}}
\makeatother
\title[Hidden permutations and free copies]{Hidden permutations and free copies\\
 in the asymptotic spectrum of tensors}
\author{\authorname}
\thanks{ORCID \href{https://orcid.org/0009-0001-0930-4719}{0009-0001-0930-4719}.
  Section~\ref{sec:end} describes the use of AI and the scope of the checks.}
\date{December 20, 2026}
\begin{document}
\begin{abstract}
One site holds a word and a permuted copy of that word. A set of
sites called the controller holds the permutation. We compute the
asymptotic price per letter after subtracting the price of the
permutation. Over any field, at every spectral point, dividing
this price by the logarithm of the alphabet size gives twice the
capacity of controlled vectors. This capacity is the minimum distance to a
point where an extra copy of the control label is free, allowing
spectral extensions that preserve all original prices. For two
control sites the free points form precisely the segment between
them. For words at different sites we prove two cases of the
detour formula proposed in \emph{The price of a hidden permutation}
(Conjecture~21). The sites may have a common projection onto the
segment, or distinct projections in a flat trapezoid. We also
give a stability bound for larger controllers.
\end{abstract}
\maketitle

\section*{From a hidden permutation to a detour in spectral space}

\subsection*{Where the question came from}

What struck me most in Section~16 of OpenAI's manuscript on the extended
Riemann hypothesis~\cite{ERH} was not the arithmetic application itself, but
the intermediate construction of \emph{reflection by a controlled
permutation}. A fixed permutation can be undone locally and has no real
cost. The situation changes completely when the permutation varies and is
known only at a set of sites---the controller. A word and its permuted copy
then contain information that cannot be reduced to the two words separately.

The manuscript introduces controlled vectors and assigns a price to the
operation of twisting a tensor by such a hidden permutation. Once the cost
of supplying the permutation itself has been subtracted, the remaining price
appears to have a geometric meaning: it measures the detour needed to reach
a point where an additional copy of the control information is free.

This seemed to me to be a self-contained problem about tensors and spectral
prices. There was no need to keep the arithmetic setting in order to study
it. The sites could be abstract, the field arbitrary, and the price could be
any point of Strassen's asymptotic spectrum. I wanted to isolate this
mechanism and understand how much of the reflection formula depends on its
particular Euclidean use, and how much is a general phenomenon.

\subsection*{The starting point: \emph{The price of a hidden permutation}}

My first paper~\cite{C} established the principle in three settings. With
one control site, it determined the asymptotic price at every spectral point
and over every field: hiding the permutation replaces the direct wire
between the input and output by two wires passing through the controller.
For tree prices over \(\mathbb C\) arising from non-crossing families of
cuts, it proved the corresponding formula for an arbitrary controller, with
the price given by the shortest route through the controller's hull. In the
Euclidean plane, taking the relevant statements of OpenAI's reflection
section as given, it extended the formula to every finite controller of
positive diameter and every pair of endpoints.

These results suggested a common law: the normalized price of a hidden
permutation is the length of the shortest path from the input \(K\) to the
output \(V\) that touches the set of points where a copy of the permutation
is free.

The general statement, however, remained open. In a general spectral
realization, write \(H_S(X)\) for this free set and define
\[
\delta_X(K,V)=\inf_{z\in H_S(X)}\bigl(d(K,z)+d(z,V)\bigr).
\]

Conjecture~21 says that the normalized price \(\tauD(K,V)\) should equal
\(\delta_X(K,V)\). This was the natural next statement to attack because it
contained all the previous cases, while replacing their special algebraic or
Euclidean arguments with a single geometric question. At the same time, it
was not clear whether the shortest detour should always be visible in the
originally chosen spectral space, or whether an extension of that space
might be needed.

\subsection*{What the new paper adds}

The new paper, \emph{Hidden permutations and free copies in the asymptotic
spectrum of tensors}, gives a general answer when the two endpoints
coincide, and proves the detour formula in new cases for two control sites.

At coincident endpoints \(K=V=x\), the result is
\[
\frac12\,\tauD(x,x)=M_x=r_{\mathrm{ext}}(x\mid S).
\]

Here \(M_x\) is the capacity of controlled vectors at \(x\): the supremum of
the normalized gains obtainable from families of vectors whose labels are
held by the controller. The quantity \(r_{\mathrm{ext}}(x\mid S)\) is the
minimum distance from \(x\) to a point where an extra copy of the control
label is free, allowing price-preserving extensions of the original
configuration. Importantly, this minimum is attained.

Thus the price is exactly twice the controlled-vector capacity, and that
capacity is exactly a nearest-free-point distance in an extension. The proof
connects the two sides directly. At coincident ends, the permutations
themselves form a controlled family. Conversely, a finite matching
construction recovers two independently controlled families from a suitable
list of permutations. This works over arbitrary fields, including when the
two formal endpoints occupy different slots at the same physical site.

For distinct endpoints, the paper also establishes the general bounds
\[
\max\{d(K,V),\,M_K+M_V\}
\leq \tauD(K,V)
\leq \delta_X(K,V).
\]

The remaining difficulty is therefore to understand when the lower bound
captures the whole detour.

With two control sites \(a\) and \(b\) at positive distance, the geometry
becomes explicit. The points where an additional control copy is free are
exactly the points of the segment \([a,b]\), and the capacity \(M_x\) is the
distance from \(x\) to that segment. If \(K\) and \(V\) have the same
projection \(h\) onto the segment, the lower bound \(M_K+M_V\) meets the
upper bound through \(h\), proving the conjectured formula.

The paper also settles a case with different projections. When the relevant
configuration is an isometrically embedded flat trapezoid, with projections
separated by a distance \(L_0\) and positive heights \(u,v\), the price is
\[
\sqrt{L_0^{2}+(u+v)^{2}}.
\]

This is a genuinely different-detour case: the two endpoints cannot simply
be treated independently. A midpoint lower bound detects the separation
between their projections, and a route through an intermediate point of the
free segment attains exactly that bound. For larger controllers, the paper
additionally gives a quantitative stability estimate for the possible gap.

If I had to choose the most important result, I would choose the
coincident-endpoint formula. It explains precisely what controlled vectors
measure, rather than using them merely as a technical device for lower
bounds, and it identifies the algebraic capacity with a distance without
restricting the field or selecting a special price. The flat-trapezoid
result is perhaps the most geometrically satisfying, because it shows that
the method can also detect the displacement between two different
projections---the point at which the problem stops looking like two separate
one-endpoint problems.

\subsection*{What remains open, and how I worked}

This is not a proof of Conjecture~21 in full generality. Two distinct
obstacles remain.

The first concerns controllers with three or more sites. A free point in a
price-preserving extension could, in principle, be strictly closer to \(x\)
than any free point in the original spectral hull. If that happened, it
would already refute the detour formula in that hull at coincident
endpoints. A natural approach would be to project the extended configuration
back onto the original hull, but one would need to know that projection
preserves freeness, or at least that some free point retains the required
distance.

The second obstacle already appears with two control sites and distinct
endpoints. The individual capacities \(M_K\) and \(M_V\) may be attained at
different points of the free segment. The midpoint bound detects this
separation in the flat trapezoid, but it is not yet known to reach the full
shortest detour for arbitrary configurations in a general spectral space.

The manuscript and its accompanying material are \textbf{a mix of
human-written and AI-generated work}. I chose the research question,
directed the project, and wrote and revised parts of the text myself. OpenAI
Codex contributed to the development of the mathematical arguments, helped
draft and revise the manuscript, and prepared the computational and Lean
checks. Claude Fable 5.2 reviewed the preliminary notes and the first full
draft, compared the construction with the work of Liu and Le Blanc,
suggested the shorter single-product selection argument, and flagged
external statements that needed closer checking.

The verification is deliberately limited and explicit. The Lean files check
the finite matching identities and several numerical, metric and price
implications. The Python tests exercise the finite constructions using exact
arithmetic in the characteristic-zero examples. They do not constitute a
formalization of the whole paper: the spectral-extension arguments, the full
tensor restrictions, the selection procedure and the asymptotic estimates
remain in prose. The imported results have not been independently reproved
here, and the manuscript has not undergone independent expert review or an
exhaustive priority search.

For me, the main progress is therefore not only the additional cases in
which the formula is now proved. It is also that the general conjecture has
been reduced to sharper questions about free points, spectral extensions and
the comparison between different endpoints, with tools that make those
questions more accessible than before.

\section{The cost of keeping both words}\label{sec:intro}

A word $w$ of length $n$ over $[D]=\{1,\ldots,D\}$ is held at $K$.
A site $V$ receives $\pi w$, where $(\pi w)_{\pi(i)}=w_i$.
If $\pi$ is fixed, a local change of basis at $V$ reverses it.
Suppose instead that $\pi$ varies and that a nonempty set $S$ of
sites holds a copy of its label. Even when $K=V$, the two words
together can reveal information about that label.

We work over an arbitrary field $\F$. Fix a spectral point $F$ on
a finite set $B$ of at least two sites, with $S\subseteq B$ and
$K,V\in B$. Write $J=\log F$, using natural logarithms. A common
label of size $m$ on $A$ has price $W(A)\log m$, with $W(B)=1$.
A wire is a label held at two sites, and $d(x,y)=W(\{x,y\})$ is
their distance. Section~\ref{sec:rules} recalls the precise rules.

The tensor for our problem is
\begin{equation}\label{eq:T}
 T_n^{S,D}(K,V)=
 \sum_{\pi\in\Sym_n}\ \sum_{w\in[D]^n}
 e_\pi^{\otimes S}\otimes e_w^{(K)}\otimes e_{\pi w}^{(V)} .
\end{equation}
The notation $e_i^{\otimes S}$ places one copy of $e_i$ at each site of
$S$. Slots at the same site are grouped into one tensor factor. Thus
when $K=V$ the two words still occupy separate slots.
For $D\ge2$ define
\begin{equation}\label{eq:tau}
 f_n=J(T_n^{S,D}(K,V))-\wt\log(n!),\qquad
 \tauD(K,V)=\lim_{n\to\infty}\frac{f_n}{n\log D}.
\end{equation}
Lemma~\ref{lem:list} proves existence of the limit. We keep the
alphabet size explicit in the notation.

\subsection{Two ways to measure a free copy}
Let $X$ be a complete geodesic spectral realization of the sites.
In particular $X$ carries prices on finite configurations, agrees
with $J$ on $B$ and is $\operatorname{CAT}(0)$
\cite[Theorem~3.15(1)]{Z}. Define
\[
 H_S(X)=\{z\in X: W(S\cup\{z\})=\wt\},\qquad
 \delta_X(K,V)=\inf_{z\in H_S(X)}\bigl(d(K,z)+d(z,V)\bigr).
\]
We call points of $H_S(X)$ \emph{free over $S$}. The proposed
detour formula of \cite[Conjecture~21]{C} is
$\tauD(K,V)=\delta_X(K,V)$. It compares a tensor on finitely many
sites with a minimization in a given space.

A \emph{same-scale extension} $\widehat F$ to $B\cup\{o\}$ is a
spectral point agreeing with $F$ on every old tensor padded by a
trivial slot at $o$. Let
\[
\rd(x\mid S)=\inf\bigl\{d_{\widehat F}(x,o):
 W_{\widehat F}(S\cup\{o\})=\wt\bigr\}.
\]
Here $\widehat F$ ranges over same-scale extensions by $o$. A duplicate of an
old controller site is admissible. We will see that the infimum is
attained.

For $x\notin S$, associate to a family $u_1,\ldots,u_m\in\F^r$ the
controlled tensor
\[
 X_x(u)=\sum_{i=1}^{m}e_i^{\otimes S}\otimes u_i^{(x)},\qquad
 M_x=\sup_{\substack{m\ge1,\ r\ge2,\ u\\X_x(u)\ne0}}
 \frac{J(X_x(u))-\wt\log m}{\log r}.
\]
For $x\in S$ put $M_x=0$. The controller can prepare $u_i$ at any
one of its sites and send it to $x$ on a wire. Constant nonzero
families witness the lower bound in
\[
 0\le M_x\le \min_{s\in S}d(x,s).
\]

\begin{theorem}[Variational formula]\label{thm:main}
For every field, spectral point, nonempty controller and $D\ge2$,
\begin{equation}\label{eq:diagonal}
 \boxed{\displaystyle \tfrac12\tauD(x,x)=M_x=\rd(x\mid S).}
\end{equation}
The last quantity is a minimum. For arbitrary ends,
\begin{equation}\label{eq:bounds}
 \max\{d(K,V),M_K+M_V\}\le\tauD(K,V)\le\delta_X(K,V).
\end{equation}
At coincident ends the detour formula in $X$ is equivalent to
$\dist(x,H_S(X))=\rd(x\mid S)$.
\end{theorem}

The rightmost equality in \eqref{eq:diagonal} is an application of
spectral extension. The leftmost equality has a direct tensor proof.
Each permutation in \eqref{eq:T} at coincident ends selects a vector
of dimension $D^{2n}$. Conversely, the matching in
Section~\ref{sec:matching} recovers two independently ordered families
of controlled vectors from a list of permutations.

\begin{theorem}[Two control sites]\label{thm:segment}
Let $S=\{a,b\}$ with $d(a,b)>0$, and put $I=[a,b]$ in $X$.
Then $H_S(X)=I$ and $M_x=\dist(x,I)$. For the midpoint
$m=[K,V]_{1/2}$ and the projection $q$ of $V$ onto $I$,
\begin{equation}\label{eq:midintro}
  2d(m,q)\le \tauD(K,V)\le
       \min_{z\in I}\bigl(d(K,z)+d(z,V)\bigr).
\end{equation}
The analogous lower bound holds with the projection of $K$.
The detour formula follows in each of the following situations.
\begin{enumerate}
\item The projections of $K$ and $V$ coincide at $h$. Then
$\tauD(K,V)=d(K,h)+d(h,V)$.
\item The projections $p,q$ are distinct. Put $L_0=d(p,q)$.
Suppose $X$ contains an isometric copy of the convex Euclidean
trapezoid with $p=(0,0)$, $q=(L_0,0)$, $K=(0,u)$ and $V=(L_0,v)$
for $u,v>0$. Then $\tauD(K,V)=\sqrt{L_0^2+(u+v)^2}$.
\end{enumerate}
\end{theorem}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{figures/routes.pdf}
\caption{Two ways to attain the detour price. On the left the two
distances to the segment add. On the right the midpoint bound gives
twice the length of $mq$. The route through $h$ has exactly that
length. The drawings show the relevant parts of the segment.}
\label{fig:routes}
\end{figure}

For example, set $L_0=2$ and $u=v=1$. The sum of distances to the
segment is $2$. The midpoint estimate raises the lower bound to
$2\sqrt2$. Only the indicated flat region is needed. The ambient
space can extend beyond it with other geometry.

\subsection{Background and scope}
The reflection construction in \cite[\S16]{ERH} introduced the
controlled vectors and the price of twisting a tensor by a permutation.
The motivation there is an estimate on shared labels in a Euclidean
plane. The present paper concerns tensor prices throughout and uses
no arithmetic conclusion of that manuscript.

The earlier paper \cite{C} treats one control site over arbitrary
fields, a family of tree prices over $\mathbb C$, and the plane under
its stated hypotheses. We use its two-alphabet construction, its
selection argument and the question about general spectral spaces.
Our purpose here is to identify exactly what the controlled vectors
measure for a general price, and to derive consequences under local
metric hypotheses. A single twisted wire is enough for our selection.

The exact extension criterion comes from \cite[Theorem~5.1]{MM}
in the form of \cite[Theorem~3.14]{Z}. The segment argument uses
the copositive inequality of \cite[Lemma~3.2]{Z}. The bit-string
matching develops the explicit additive matchings of \cite{Lean}
and \cite[\S24.6, (24.8)]{LB}. The full-sum identity and midpoint
comparison follow the line of \cite[Lemmas~11.3--11.4 and
Theorem~11.5]{Liu}, using \cite[Corollary~3.24]{BV}. We give the
details that allow the field to be arbitrary and the two formal
ends to have the same physical position.

\section{Prices and lists of permutations}\label{sec:rules}

\subsection{Conventions}
A tensor on $B$ has one finite-dimensional factor at each site.
Write $U\restr T$ when $U$ is the image of $T$ under a product of
local linear maps. Products and full direct sums of tensors are taken
site by site. Omitted factors have dimension one. We use the
asymptotic spectrum of Strassen \cite{Str}. A spectral point $F$ is
monotone for $\restr$, multiplicative on products and additive on
full direct sums, with $F(0)=0$ and $F(\unit)=1$. Every nonzero
tensor restricts to $\unit$, so $J$ is finite on nonzero tensors.
We set $J(0)=-\infty$.

For $\varnothing\ne A\subseteq B$ write
$\diag_A(r)=\sum_{i=1}^{r}e_i^{\otimes A}$.
The function $r\mapsto F(\diag_A(r))$ is multiplicative and
nondecreasing, hence equals $r^{W(A)}$ by comparison of powers.
In particular $W(B)=1$ and singletons have width zero.
Deleting copies by contraction proves monotonicity of $W$.
When the two ends of a wire coincide we retain both slots, so its
price is zero. Wires compose by contraction, which proves the
triangle inequality. Moving a slot of dimension $r$ from $x$ to
$y$ changes its price by at most $d(x,y)\log r$, by supplying a
wire in either direction. Thus sites at distance zero can be
identified. We use the metric quotient whenever distances are involved.

We also use positive multiples of $\log F$. On a finite support of
width $b>0$, the full direct sum has price
$b\log\sum_i\exp(J(T_i)/b)$, by the restriction rule for spectral
prices \cite[\S2]{Eucl}. An ordinary sum of $N$ tensors in one
format is a restriction of the full direct sum, hence
\begin{equation}\label{eq:ordinary}
 J\Big(\sum_i T_i\Big)\le\max_i J(T_i)+b\log N .
\end{equation}
All widths and distances scale with the price. We apply the
same-scale extension theorem at scale one, rescaling if necessary.

\subsection{Geometric and copying rules}
We use the geodesic realization and joint convexity theorems
\cite[Proposition~3.3, Corollary~3.4 and Theorem~4.3]{Eucl},
also stated in \cite[\S3]{ATG} and \cite[Theorem~3.15(1)]{Z}.
Every finite spectral configuration admits a price-preserving
realization in a complete geodesic $\operatorname{CAT}(0)$ spectral
space. Prices of a fixed tensor are convex under simultaneous
constant-speed geodesic movement of its slots. In particular $H_S(X)$
is closed and convex. Indeed, the price of an extra binary diagonal
slot is continuous by transport, convex in its position, and at least
the price before adjoining the slot. At each site of $S$ duplication
is a local operation. Thus the closed convex hull of $S$ is free.
Adjoining finitely many points from the hull of $B$ preserves the
total width, by applying this argument one point at a time
\cite[Lemma~3.18]{Z}.

We use the following stronger copying rule for a label carried by a
tensor \cite[Lemma \emph{Reveal}]{ERH}. Suppose a label of size $N$
is present in standard basis slots at every site of the nonempty set
$A$. Copying it also to the remaining sites of $C\supseteq A$
increases the price by at most
\begin{equation}\label{eq:reveal}
 \bigl(W(C)-W(A)\bigr)\log N.
\end{equation}
In the notation of \cite{ERH}, a value is available if each
summand's local classical indices determine it. In
$\sum_{i=1}^N e_i^{\otimes A}\otimes U_i$ these indices already
give $i$, however the other slots of $U_i$ depend on $i$.
The finite-set clause of \emph{Reveal} applies to any multiple of
$\log F$ with nonnegative scale. Its proof passes to the algebraic
closure while preserving the original prices \cite[Lemma~2.3]{Eucl}.
In particular, adjoining a free copy of the permutation to the
controller leaves \eqref{eq:tau} unchanged. The reverse restriction
just erases that slot.

\subsection{Lists and normalization}
We state the list argument in the form needed later for selection.
Take a tensor $U$ with its slots placed at sites of $B$. Designate
some slots for permutation. A site may contain both designated and
undesignated slots. For a list $\mathcal L=(\pi_1,\ldots,\pi_N)$
in $\Sym_n$ let
\[
 \Tw_{\mathcal L}(U)=\sum_{i=1}^N e_i^{\otimes S}
          \otimes \pi_i^{\rm des}(U^{\otimes n}).
\]
Here $\pi^{\rm des}$ permutes the $n$ copies at each designated slot.
For the full group list write $\Tw_n(U)$ and set
\[
 t_n(U)=J(\Tw_n(U))-\wt\log(n!),\qquad t_0(U)=0
 \quad (U\ne0).
\]
The wire $E_D(K,V)$ has one designated end at $V$. Its full twist
is \eqref{eq:T} and its $t_n$ is $f_n$.

\begin{lemma}[List comparison]\label{lem:list}
For every nonzero $U$ and every nonempty list, allowing repetitions,
\begin{equation}\label{eq:list}
 J(\Tw_{\mathcal L}(U))-\wt\log N\le t_n(U).
\end{equation}
Moreover $t(U)=\lim_n t_n(U)/n=\sup_n t_n(U)/n$ is finite.
\end{lemma}

\begin{proof}
We recall the argument of \cite[Lemma~16.6]{ERH}.
Write $A=\sum_{i=1}^r e_i^{\otimes S}\otimes U_i$, where all
$J(U_i)=p$. Reveal $i$ on the whole physical support of width $b$.
The result is locally equivalent to the full direct sum of the $U_i$,
since every site can now select its own block using $i$. Thus
\[
 p+b\log r=J\Big(\bigoplus_i U_i\Big)
    \le J(A)+(b-\wt)\log r .
\]

Concatenate the $n!$ left translates of $\mathcal L$. Each translate
has the original price, since a fixed permutation is local at all
designated slots. Apply the block estimate with the translate as
block index. Every group element now occurs $N$ times. Relabelling
at $S$ identifies the concatenation with
$\Tw_n(U)\otimes\diag_S(N)$, giving \eqref{eq:list}.

The list of permutations preserving two consecutive blocks of
lengths $n$ and $k$ gives $t_{n+k}(U)\ge t_n(U)+t_k(U)$.
For a linear upper bound, prepare $U^{\otimes n}$ at a site of $S$
where the permutation is available. Perform the permutation locally
and send out all slots on wires. Beyond the copied permutation the
cost is at most $n$ times the sum over slots of the distance sent
times the log dimension. Superadditivity proves the assertion.
\end{proof}

Keeping the full list index matters over every field. Different
entries with the same permutation retain different basis labels.
Combining them before evaluating the tensor could even produce
zero coefficients in positive characteristic.

The one-element list containing the identity gives
$\tauD(K,V)\ge d(K,V)$. Conversely, for $z\in H_S(X)$ start
with the permutation on $S\cup\{z\}$ and two $D^n$-wires from $z$
to $K,V$. Contract at $z$ with the functional that, conditional on
$\pi$, requires the second word to be $\pi$ applied to the first.
Keep the permutation slots on $S$. This realizes \eqref{eq:T}
and proves
\begin{equation}\label{eq:route}
  \tauD(K,V)\le d(K,z)+d(z,V).
\end{equation}
The same construction works for a free site in any extension
preserving the old prices. If either end is free in $X$, the two
bounds give $\tauD(K,V)=d(K,V)$.

\section{Controlled vectors from a single permutation}\label{sec:matching}

The next lower bound is the algebraic part of the proof.
It uses the two families of \cite[\S5.3]{C}. We give a finite
matching that also works when the field is infinite. Its size may be
large, but it stays fixed while the word length tends to infinity.

\begin{prop}\label{prop:lower}
For $K,V\notin S$, including $K=V$, one has
$\tauD(K,V)\ge M_K+M_V$.
\end{prop}

\begin{proof}
\emph{Fix two families.}
Take nonzero controlled tensors $X_K(u)$ and $X_V(v)$ with
alphabets $[m_1],[m_2]$ and a common vector dimension $r\ge2$.
Write
\[
  g_K=J(X_K(u))-\wt\log m_1,\qquad
  g_V=J(X_V(v))-\wt\log m_2,\qquad
  b_0=\lceil\log_D(2r)\rceil .
\]
We first show that
\begin{equation}\label{eq:fixed}
 \tauD(K,V)\ge \frac{g_K+g_V}{b_0\log D}.
\end{equation}

\emph{A common type.}
For a positive integer $\ell$, split $X_K(u)^{\otimes\ell}$ by
the vector $\alpha$ of letter counts in a word of length $\ell$.
There are at most $(\ell+1)^{m_1}$ such types. By
\eqref{eq:ordinary} some type part $X_{K,\alpha}$ satisfies
\[
 J(X_{K,\alpha})\ge\ell J(X_K(u))-O(\log(\ell+1)).
\]
Choose $\beta$ independently in the same way for $X_V(v)$.
All constants at this stage may depend on the two fixed families.

On $\mathcal A=[m_1]\times[m_2]$ take the type
$\gamma_{ij}=\alpha_i\beta_j$ of length $\ell^2$. Let
$\mathcal W$ be its word set and $N=|\mathcal W|$.
For $w=((i_s,j_s))_{s=1}^{\ell^2}\in\mathcal W$ put
\[
 Z_K=\sum_{w\in\mathcal W} e_w^{\otimes S}
           \otimes\bigotimes_s u_{i_s},\qquad
 Z_V=\sum_{w\in\mathcal W} e_w^{\otimes S}
           \otimes\bigotimes_s v_{j_s}.
\]
The two tensors use the same word set. Their copies below will have
\emph{independent} word indices. We claim that
\begin{equation}\label{eq:types}
 J(Z_x)-\wt\log N\ge \ell^2g_x-O(\ell\log(\ell+1)),
 \qquad x=K,V ,
\end{equation}
where the subscripts denote roles even at a coincidence.

Indeed each first-coordinate word of type $\ell\alpha$ lifts to
the same number of words in $\mathcal W$. One can distribute the
second letters separately on the positions of each first letter,
and permutations of positions identify the fibers. If there are
$N_1$ first-coordinate words, local relabelling on $S$ gives
\[
 Z_K\simeq X_{K,\ell\alpha}\otimes\diag_S(N/N_1).
\]
Project one controller slot onto the concatenations of $\ell$ words
of type $\alpha$. This restricts $X_{K,\ell\alpha}$ to
$X_{K,\alpha}^{\otimes\ell}$ up to relabelling. Since
$N_1\le m_1^{\ell^2}$, subtracting $\wt\log N$ proves
\eqref{eq:types} on the left. The other marginal gives the right
inequality.

\emph{A finite matching.}
Put $P_c=u_i v_j^{\tp}$ for $c=(i,j)$, and
$\mathcal E=\{0,1\}^{\mathcal A}$, $Q=|\mathcal E|$.
For $e\in\mathcal E$ let $e^c$ denote the vertex with bit $c$ flipped.
Define
\[
 R_e=\sum_{c\in\mathcal A}e_cP_c,\qquad
 A_e=[\,I_r\ \ R_e\,],\qquad B_e=[\,-R_e^{\tp}\ \ I_r\,].
\]
Pad both maps by zero columns to width $D^{b_0}$. Then
\begin{equation}\label{eq:flip}
 A_e B_{e^c}^{\tp}=R_e-R_{e^c}=(2e_c-1)P_c .
\end{equation}
The map $e\mapsto e^c$ is a bijection of vertices even when some
matrices coincide. In characteristic two the sign is one.

Le Blanc \cite[\S24.6, (24.8)]{LB} uses an additive matching on a
finite matrix span for one family. A related matching on all square
matrices occurs in \cite{Lean}. Here the finite indexing set consists
of bit strings, so it remains finite in characteristic zero and
over infinite fields of positive characteristic. The two vector
families can be unrelated.

\emph{One list, with independent choices.}
Give each vertex $\ell^2$ blocks at each end. A block consists of
$b_0$ lanes. Independently choose a word from $\mathcal W$ for
each of the $2Q$ vertex and end pairs. For each letter $c$ match
its $j$th occurrence at left vertex $e$ to its $j$th occurrence
at right vertex $e^c$. Both words have exactly $\gamma_c$ such
occurrences. A target block determines its letter, its rank among
occurrences and its source vertex, so every target is used once.
Preserve the order of lanes within each block. This gives a list
of $N^{2Q}$ permutations on $n=b_0 Q\ell^2$ lanes.

\emph{Recovering the words.}
In this particular list all permutations are distinct. Read the
vertex of each source block and that of its target. The unique bit
where the two vertices differ is the letter at both positions.
This recovers every left word and every right word, even if several
letters give the same outer product. The list comparison itself
allows repetitions. The extra injectivity here comes from keeping
the vertices as block indices.

Apply $A_e$ at the left blocks and $B_e$ at the right blocks of
vertex $e$. These fixed maps do not depend on the chosen words.
A paired wire becomes the two prescribed vectors by
\eqref{eq:flip}, up to a sign. Each letter $c$ occurs $\gamma_c$
times at each source vertex and exactly $Q/2$ source vertices
have $e_c=0$. Hence the total sign $(-1)^{Q\ell^2/2}$ is constant
and can be removed at one site of $S$.
The list label at each controller site records
the entire tuple of choices.
Splitting this label into its coordinates leaves precisely
\[
 Z_K^{\otimes Q}\otimes Z_V^{\otimes Q}.
\]
All operations remain local if the two ends occupy different slots
at a single physical site. By \eqref{eq:list} and \eqref{eq:types},
\[
 f_n\ge Q\bigl(J(Z_K)+J(Z_V)-2\wt\log N\bigr)
 \ge Q\bigl(\ell^2(g_K+g_V)-O(\ell\log(\ell+1))\bigr).
\]
Divide by $n\log D$ and let $\ell\to\infty$ with both families
fixed. This proves \eqref{eq:fixed}.

\emph{Matching the dimensions.}
For $\eps>0$, choose the original families separately so that
their normalized gains are at least $M_x-\eps$, with respective
dimensions $r_x\ge2$. For a large real number $A$ take
$\lfloor A/\log r_x\rfloor$ tensor powers of each family and pad
its vectors to $r=\lceil e^A\rceil$. Independent control labels
combine into one product alphabet. Padding is reversible by
restriction, so the new gains are the original gains times the
respective exponents. Since $b_0\log D=A+O_D(1)$, applying
\eqref{eq:fixed} and sending $A$ to infinity gives the lower bound
$M_K+M_V-2\eps$. Let $\eps\downarrow0$.
\end{proof}

When $K=V=x\notin S$, \eqref{eq:T} is itself a controlled family
with $n!$ labels and vector dimension $D^{2n}$. Its vector for
$\pi$ is $\sum_w e_w\otimes e_{\pi w}$. Thus $f_n\le 2nM_x\log D$.
Together with Proposition~\ref{prop:lower} this proves
$\tauD(x,x)=2M_x$. If $x\in S$, the same equality follows from
\eqref{eq:route}. If just one end is in $S$, the remaining capacity
is at most the distance to that end by the transmission bound.
This completes the proof of \eqref{eq:bounds}.

\section{Realizing the capacity as a distance}\label{sec:extension}

\subsection{The extension test}
Give the arbitrary field $\F$ the trivial valuation in
\cite[Theorem~5.1]{MM}. The valuation ring is then all of $\F$,
so every linear map is integral. Use scale one, with base $B$
and a single new site $o$. This is precisely the setting of
\cite[Definitions~3.12--3.13 and Theorem~3.14]{Z}, with base-two
logarithms converted to natural ones on both sides. For a tensor
$U$ on the enlarged support put
\[
 \beta_J(U)=\sup_{k\ge1}\ \frac1k\sup_{\lambda}
 J\bigl(\lambda_o(U^{\otimes k})\bigr).
\]
Here $\lambda_o$ contracts all $k$ slots at $o$ by one arbitrary
linear functional and leaves the old slots untouched.
For a family of upper bounds $J'(U_i)\le c_i$ on nonzero tensors,
a single same-scale extension satisfies all of them if and only if
\begin{equation}\label{eq:test}
 \beta_J(U_{i_1}\cdots U_{i_j})\le\sum_{\nu=1}^j c_{i_\nu}
\end{equation}
for every nonempty finite list, with repetitions. The same extension
preserves $J$ on every old tensor with a trivial slot at $o$.
The mixed products are essential here. Minimizing each price
separately could give different extensions.

\begin{prop}\label{prop:attains}
For each $x$ there is a same-scale extension by $o$ with $o$ free
over $S$ and $d(x,o)=M_x$. Every free $o$ in any such extension
satisfies $d(x,o)\ge M_x$.
\end{prop}

\begin{proof}
The assertion is immediate for $x\in S$, by duplicating $x$.
For $x\notin S$, contract at $o$ the product
\[
 \diag_{S\cup\{o\}}(m)\, E_r(o,x).
\]
An arbitrary linear functional at $o$ specifies one coefficient
for every pair $(i,j)\in[m]\times[r]$. The resulting tensors are
exactly the controlled families $X_x(u)$. For a free site this gives
\[
 J(X_x(u))\le\wt\log m+d(x,o)\log r,
\]
hence the lower bound on distance.

For attainment prescribe the following two upper bounds,
\[
 J'(\diag_{S\cup\{o\}}(2))\le\wt\log2,\qquad
 J'(E_2(o,x))\le M_x\log2.
\]
A product with multiplicities $a,b$ raised to the $k$th power
has the above form with $m=2^{ak}$ and $r=2^{bk}$.
If $r\ge2$ the definition of $M_x$ bounds every contraction by
$k(a\wt+bM_x)\log2$, also when $m=1$. For $r=1$ the result is
a restriction of $\diag_S(m)$, since the scalar for each letter
can be applied at one controller site. This checks \eqref{eq:test}.
The new diagonal has width at least $\wt$ by contraction, hence
exactly $\wt$. The wire has distance at most $M_x$, so the lower
bound just proved gives equality. This is the extension step of
\cite[Claim~16.5]{ERH} in the present setting.
\end{proof}

This proves Theorem~\ref{thm:main}. To compare the two minima,
note that a point free over $S$ in $X$ is also free over $B$ by
\eqref{eq:reveal} applied to a label already on $B$. Thus adjoining
such a point gives a same-scale extension. In particular
\begin{equation}\label{eq:comparison}
 W(S\cup\{x\})-\wt\le M_x\le\dist(x,H_S(X)).
\end{equation}
The left inequality uses two distinct basis vectors in dimension
two for the controlled family. Thus $M_x=0$ precisely for a free
site. The equality of the two minima for a general controller
remains a separate issue.

\subsection{Two sites force a segment}
We use the copositive inequality of \cite[Lemma~3.2]{Z}.
In our units, for sites $x_1,\ldots,x_k$
in a set of width at most $w$ and numbers $\lambda_i\ge0$, it gives
\begin{equation}\label{eq:cop}
 4\sum_{i<j}\lambda_i\lambda_j d(x_i,x_j)
       \le w\Big(\sum_i\lambda_i\Big)^2 .
\end{equation}
It applies in any of the geodesic realizations in use, by restriction
to a finite support and rescaling. At width zero it is immediate.

\begin{lemma}\label{lem:segment}
If $d(a,b)=L>0$, then $W(\{a,b,z\})=L$ if and only if
$z\in[a,b]$ in a complete geodesic $\operatorname{CAT}(0)$
spectral space.
\end{lemma}

\begin{proof}
For the forward implication take weights $(1,1,t)$ in
\eqref{eq:cop}. For every $t>0$,
\[
 4L+4t\bigl(d(a,z)+d(z,b)\bigr)\le L(2+t)^2.
\]
Cancel $4L$, divide by $4t$ and let $t\downarrow0$.
The triangle inequality forces $d(a,z)+d(z,b)=L$.
Thus the concatenation of the segments from $a$ to $z$ and from
$z$ to $b$ has length $d(a,b)$. By uniqueness of geodesics in a
$\operatorname{CAT}(0)$ space, this path traces $[a,b]$.
The converse follows by convexity of the extra diagonal slot price
between $a$ and $b$ and monotonicity under deletion of that slot.
\end{proof}

\begin{prop}\label{prop:mesh}
For $S=\{a,b\}$ of positive diameter, $M_x=\dist(x,[a,b])$
in every complete geodesic spectral realization of the old data.
\end{prop}

\begin{proof}
Let $L=d(a,b)$ and $r_X=\dist(x,[a,b])$. The previous lemma and
\eqref{eq:comparison} give $M_x\le r_X$. For each $N\ge1$ fix
\emph{before extension} the finite mesh in the original space
\[
 y_j=[a,b]_{j/N},\qquad 0\le j\le N.
\]
Enlarge $B$ by these points. Its width remains one by convexity.
Every tensor in the definition of $M_x$ uses only $S$ and $x$,
so the capacity stays the same.

Apply Proposition~\ref{prop:attains} to this enlarged base and
realize the extension in a complete geodesic spectral space.
Lemma~\ref{lem:segment} places the new site $o_N$ on the segment
from $a$ to $b$ in that space. Each $y_j$ still lies at fraction
$j/N$ of this same segment, since its two endpoint distances are
preserved. Hence $d_{\rm new}(o_N,y_j)\le L/(2N)$ for some $j$.
The crucial old distance that is preserved is $d(x,y_j)$. Thus
\[
 r_X\le d_X(x,y_j)=d_{\rm new}(x,y_j)
       \le M_x+\frac{L}{2N}.
\]
Let $N\to\infty$. No two choices of $o_N$ have to live in a common
space.
\end{proof}

This finite argument uses the base enlargement mechanism of
\cite[\S5, Lemma~5.2]{MM}. The general determination theorem
\cite[Theorem~3.15(2)]{Z} would also identify the old hull.
The need to preserve the mesh distances can be seen already in
\cite[\S5.2]{C}. A Euclidean equilateral triangle of side $2/3$
and the three leaves of a tripod with legs $1/3$ have identical
pair distances and total width one at their respective plane and
tree prices. The distance from one vertex to the opposite segment
is $\sqrt3/3$ in the triangle and $1/3$ in the tripod.

If $K$ and $V$ have a common projection $h$ on $[a,b]$, the lower
bound $M_K+M_V$ now coincides with the upper bound obtained by
routing through $h$. This proves the first case of
Theorem~\ref{thm:segment}.

\section{A stability bound for larger controllers}\label{sec:quant}

For a controller with more sites, the diameter and the width still
bound how far a free copy can lie from a diameter segment. This
gives an estimate that uses no selection of a price on two pages.

\begin{prop}\label{prop:quant}
Let $S$ have diameter $L>0$ attained at $a,b$, and write
$I=[a,b]$, $w=\wt$. Put
\begin{equation}\label{eq:rho}
 U=w+\sqrt{w(w-L)},\qquad \rho=\tfrac12\sqrt{U^2-L^2}.
\end{equation}
Every point free over $S$ is within $\rho$ of the diameter
segment in its realization. In the original space,
\[
 M_x\ge \dist(x,I)-\rho .
\]
If $p_K,p_V$ are the projections onto $I$, then
\begin{equation}\label{eq:gap}
 0\le \delta_X(K,V)-\tauD(K,V)
           \le d(p_K,p_V)+2\rho.
\end{equation}
In particular the error bound for coincident ends is $2\rho$.
\end{prop}

\begin{proof}
If $z$ is free, the width of $\{a,b,z\}$ is at most $w$.
Let $u=d(a,z)$, $v=d(z,b)$ and $s=u+v\ge L$.
For $s>w$, take weights $(w,w,2(s-w))$ in \eqref{eq:cop}.
After division by $4w$ the result is
$wL+2(s-w)s\le s^2$, hence $(s-w)^2\le w(w-L)$.
When $s\le w$ this follows from $s\ge L$. Thus $s\le U$.

For $y=[a,b]_{u/s}$ the squared-distance inequality gives
\[
 d(z,y)^2\le (v/s)u^2+(u/s)v^2-(uv/s^2)L^2
       =uv(1-L^2/s^2)\le\tfrac14(U^2-L^2).
\]
This holds also in the extension used for any fixed mesh as in
Proposition~\ref{prop:mesh}. Choose a mesh point within $L/(2N)$
of the point $y$ corresponding to $o_N$. Then
$\dist(x,I)\le M_x+\rho+L/(2N)$, and let $N$ grow.

Every point of $I$ is free over $S$. Use the route from $K$ through
$p_K$ to $V$, bounding its last part by the way through $p_V$.
Subtract $M_K+M_V$ and apply Theorem~\ref{thm:main} to obtain
\eqref{eq:gap}.
\end{proof}

When $w=L$, Lemma~\ref{lem:segment} places every site of $S$
on $I$. Adding the intervening control copies to $\{a,b\}$
costs zero by \eqref{eq:reveal}, so all conclusions for two
control sites apply to this controller as well.

\section{A midpoint bound from one additional site}\label{sec:selection}

To detect the separation of two different projections we will use a
single formal copy $V_2$ of the output site. The main point is to
obtain one spectral price which agrees with the twist on the wire
joining $V_1$ to $V_2$. Convexity will be used for that price.

\subsection{Two pages and one designated slot}
Let $B_1$ consist of all physical sites in use and let $C\subseteq B_1$
be the nonempty controller at this stage. We assume $V\notin C$.
Write $V_1$ for $V$ on the first page. Set
\[
 B_2=C\cup\{V_2\},\qquad \mathcal I=B_1\sqcup_C B_2,
 \qquad B_2^{\rm phys}=C\cup\{V\}.
\]
Thus $\mathcal I$ is a set of abstract sites with just one site
beyond $B_1$. To compute $t_n$ and $t$ of a tensor on $\mathcal I$,
use the construction of Section~\ref{sec:rules} with controller $C$
and designate only the slot at $V_2$. The $V_2$ slot is then placed
at the physical site $V$ alongside $V_1$. Call a tensor supported
on $B_i$ a page tensor and use $J$ on that page via its physical
placement. Write products by juxtaposition.

\begin{lemma}\label{lem:twist}
The functions $t_n$ are monotone under restriction on the abstract
sites. For nonzero tensors $Y,Z$ one has
\[
 t_n(YZ)\le t_n(Y)+t_n(Z).
\]
If $Y$ is a page tensor, then $t_n(Y)=nJ(Y)$ and equality holds in
the product inequality. These statements pass to $t$ after division
by $n$ and passage to the limit.
\end{lemma}

\begin{proof}
A local map repeated on every lane commutes with the lane permutation.
At a collision the maps act on separate factors.
For a first-page tensor, its $n$th power passes through the twist
unchanged. For a second-page tensor, at each controller site use
$\pi$ to permute the copies of its local slot by the same permutation
as at $V_2$. This acts identically on the tensor power of that
factor. The changes are invertible and leave the other tensor alone.

For the inequality, take two independent twists with permutations
$\pi_1,\pi_2$. At $C$ relabel the pair by $(\pi_1,\sigma)$ with
$\sigma=\pi_2\pi_1^{-1}$. On each fixed $\sigma$ block a fixed
permutation of the designated slots of $Z$ undoes $\sigma$.
Every block therefore has price $J(\Tw_n(YZ))$.
The block estimate in Lemma~\ref{lem:list} gives
\[
 J(\Tw_n(Y))+J(\Tw_n(Z))
       \ge J(\Tw_n(YZ))+W(C)\log(n!).
\]
Subtracting the two independent control costs proves the claim.
\end{proof}

\subsection{Full sums at the two scales}
Put $b=W(B_1)>0$ and
\[
 \alpha=b+W(B_2^{\rm phys})-W(C)\ge b,\qquad
 \Phi(Y)=\exp(t(Y)/\alpha)\quad(Y\ne0),\qquad\Phi(0)=0.
\]
Use $\oplus_{\mathcal I}$ for direct sum at all abstract sites.
The following computation specializes \cite[\S6.1]{C} to the
one-index setting of \cite[Lemma~11.3]{Liu}. We include the scales
because $V_1$ and $V_2$ are evaluated at a single physical site.

\begin{lemma}\label{lem:sum}
$\Phi(Y\oplus_{\mathcal I} Z)=\Phi(Y)+\Phi(Z)$.
\end{lemma}

\begin{proof}
A zero summand may be deleted by mutual restriction. Otherwise
a binary word $c$ of length $n$ chooses $Y$ or $Z$ in each lane
on page one. The second copy $V_2$ sees $d=\pi c$.
The sites of $C$ know $c$ and $\pi$, hence also $d$.
The number $j$ of occurrences of $Y$ is readable everywhere.
Consequently the $j$-sectors form a full direct sum on the physical
set $B_1$.

Write $N_j=\binom nj$. In a sector, order the lanes by the chosen
summand, preserving the order within each letter. The sorting is
local using $c$ on the first page and $d$ at $V_2$. At the
controller the relabelling
\[
 (c,\pi)\longleftrightarrow(c,d,\pi_Y,\pi_Z),
 \qquad(\pi_Y,\pi_Z)\in\Sym_j\times\Sym_{n-j}
\]
is bijective. The two internal permutations match occurrence
ranks within the two letters. The words $c,d$ of the given weight
and the internal permutations now range independently. The sector
is thus locally equivalent to
\[
 \diag_{B_1}(N_j)\,\diag_{B_2^{\rm phys}}(N_j)\,
           \Tw_j(Y)\,\Tw_{n-j}(Z),
\]
with $\Tw_0=\unit$. In particular both word slots survive the
collision at $V$. Since $n!=N_jj!(n-j)!$, the full-sum rule gives
\begin{equation}\label{eq:sum}
 e^{t_n(Y\oplus_{\mathcal I}Z)/b}
   =\sum_{j=0}^n N_j^{\alpha/b}
          \exp\bigl((t_j(Y)+t_{n-j}(Z))/b\bigr).
\end{equation}
For fixed $Y$, $\max_{0\le j\le n}|t_j(Y)-jt(Y)|=o(n)$,
by splitting off finitely many initial terms. The same holds for
$Z$. With $p=\alpha/b\ge1$, taking the $1/p$ power on the right
of \eqref{eq:sum} gives, up to a factor $\exp(o(n))$, the
$\ell^p$ norm of the vector with entries
$N_j\Phi(Y)^j\Phi(Z)^{n-j}$. Its $\ell^1$ norm is
$(\Phi(Y)+\Phi(Z))^n$ and is at most $n+1$ times its $\ell^p$
norm. Taking $n$th roots proves the identity.
\end{proof}

\subsection{Selection}
Let $E=E_2(V_1,V_2)$ be the binary wire on the two different
abstract sites. Temporarily write $M_V(C)$ for the capacity with
controller $C$. Grouping the $j$ binary slots into an alphabet
of size $2^j$ commutes with the common permutation. Thus
Theorem~\ref{thm:main} gives, for every $j\ge1$,
\begin{equation}\label{eq:wirepowers}
 t(E^j)=2M_V(C)\log(2^j)=j\,t(E).
\end{equation}
Only powers of this single wire will be prescribed.

\begin{lemma}\label{lem:select}
There exists a spectral point $\varphi$ on $\mathcal I$ such that
$P=\alpha\log\varphi$ satisfies
\[
 P(Y)\le t(Y)\quad(Y\ne0),\qquad
 P|_{B_i}=J|_{B_i}\quad(i=1,2),\qquad P(E)=t(E),
\]
where the second page is read by its physical placement.
\end{lemma}

\begin{proof}
Let $\mathcal R$ be the semiring of tensors on $\mathcal I$ modulo
mutual restriction, with product and full direct sum. Restriction
respects both operations. Full diagonals embed $\mathbb N$ in
order, since their sizes are recovered by the rank of any
nontrivial flattening. For each nonzero $Y$,
$\unit\restr Y\restr\diag_{\mathcal I}(r)$ for some $r$, by
extracting one coefficient and expanding into simple tensors.
These are the Strassen preorder conditions over any field.

We check the hypotheses of \cite[Theorem~3.23 and
Corollary~3.24]{BV}. By Lemmas~\ref{lem:twist} and~\ref{lem:sum},
$\Phi$ is a monotone, submultiplicative, additive upper functional
with $\Phi(0)=0$ and $\Phi(\unit)=1$. Thus it fixes $\mathbb N$.
Let $\mathcal R_0$ be the subsemiring generated by the page
tensors and $E$. Each nonzero monomial satisfies
\[
 \Phi(E^jY_1Y_2)=\Phi(E)^j\Phi(Y_1)\Phi(Y_2)
 \qquad (Y_i\text{ supported on } B_i,\ j\ge0)
\]
by \eqref{eq:wirepowers} and Lemma~\ref{lem:twist}.
Products of page tensors on the same page stay on that page.
Distributivity and additivity now give multiplicativity on all
of $\mathcal R_0$, the spectrality required in \cite[Definition~3.6]{BV}.

Take subrank as the only lower functional,
$Q(Y)=\max\{r:\diag_{\mathcal I}(r)\restr Y\}$,
taking $Q(0)=0$. This is finite by flattening, monotone,
normalized, superadditive and supermultiplicative by taking sums
and products of restrictions. Since $\diag_{\mathcal I}(r)Z$ is
the full direct sum of $r$ copies of $Z$, we have
\[
 \Phi(YZ)\ge\Phi(\diag_{\mathcal I}(Q(Y))Z)=Q(Y)\Phi(Z).
\]
This is $Q$-supermultiplicativity in \cite[Definition~3.19]{BV}.
Equation~(73) of \cite[Corollary~3.24]{BV} now gives one spectral
point $Q\le\varphi\le\Phi$ with $\varphi|_{\mathcal R_0}
=\Phi|_{\mathcal R_0}$. Taking scaled logarithms proves all three
requirements simultaneously. This application follows
\cite[Lemma~11.4]{Liu} and \cite[\S6.2]{C}.
\end{proof}

\subsection{From the diagonal wire to a different input}
We give a form of the midpoint bound which makes the required
property of the controller explicit.

\begin{prop}\label{prop:mid}
Let $q\in H_S(X)$ satisfy $d(V,q)=M_V$ and put
$m=[K,V]_{1/2}$ in $X$. Then $2d(m,q)\le\tauD(K,V)$.
\end{prop}

\begin{proof}
If $V$ is free, the hypothesis gives $d(V,q)=0$ and the result
is $\tauD(K,V)\ge d(K,V)$. Otherwise include $q,m$ among the
physical sites of $B_1$. A free point over $S$ is free over $B$
and the midpoint lies in the original hull, so the scale stays
unchanged. Use $C=S\cup\{q\}$. By \eqref{eq:reveal} and contraction
this leaves the prices of both twists, with ends $K,V$ and $V,V$,
unchanged. In particular $M_V(C)=M_V$ by
Theorem~\ref{thm:main} applied at coincident ends.

Select $P$ by Lemma~\ref{lem:select}. Its wire distances $d_P$
agree with the original distances on each page. In a geodesic
realization of $P$ (with distances scaled by $\alpha$), the
common site $q\in C$ satisfies
\[
 d_P(V_1,V_2)=P(E)/\log2=2M_V,\qquad
 d_P(V_1,q)=d_P(q,V_2)=M_V .
\]
Thus $q$ is the midpoint of $V_1,V_2$. The original midpoint $m$
on page one is still the midpoint of $K_1,V_1$. By convexity of
distance between the geodesics from $V_1$ to $K_1$ and $V_2$,
\[
 2d(m,q)=2d_P(m,q)\le d_P(K_1,V_2)
          =\frac{P(E_D(K_1,V_2))}{\log D}
          \le\tauD(K,V).
\]
The last comparison uses $P\le t$. All midpoint relations were
used in the same price $P$.
\end{proof}

\begin{remark}[A single product suffices]
For Proposition~\ref{prop:mid} alone, in the nonfree case, set
\[
 R=E\,E_2(K_1,V_1)\,E_2(m,q).
\]
By Lemma~\ref{lem:twist} and \eqref{eq:wirepowers},
$\Phi(R^j)=\Phi(R)^j$ for all $j\ge1$. Additivity then gives
$\Phi(f(R))=f(\Phi(R))$ for every $f\in\mathbb N[T]$.
Consequently the $\mathbb N$-regularization in \cite[Definition~3.13]{BV}
agrees with $\Phi$ at $R$. By \cite[Theorem~3.23, (66)]{BV}
there is a spectral point $\varphi\le\Phi$ attaining $\Phi(R)$.
The three factors attain their bounds separately, since their
positive upper bounds multiply to $\Phi(R)$.

For $P=\alpha\log\varphi$ this fixes the distances of the pairs
$(V_1,V_2)$, $(K_1,V_1)$ and $(m,q)$. Each leg of the path from
$V_1$ to $V_2$ through $q$ has length at most $M_V$ by $P\le t$
on the pages. Each leg from $K_1$ to $V_1$ through $m$ has length at most
$d(K,V)/2$. The triangle inequality forces equality in all four
bounds. Hence both midpoint relations and $d_P(m,q)=d(m,q)$
hold for this single choice of $P$.
\end{remark}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:segment}]
Proposition~\ref{prop:mesh} gives the hypothesis of
Proposition~\ref{prop:mid} for the projection of $V$ onto $I$.
The upper bound follows from \eqref{eq:route} and compactness of
$I$. To interchange the ends, relabel $\pi$ by $\pi^{-1}$ and
use $\pi w$ as the input word in \eqref{eq:T}.

In the flat trapezoid, $m=(L_0/2,(u+v)/2)$ and $q=(L_0,0)$. Thus
$2d(m,q)=\sqrt{L_0^2+(u+v)^2}=:T$. The contact
$h=(L_0u/(u+v),0)$ lies in $[p,q]\subseteq I$. Direct calculation
gives
\[
 d(K,h)=\frac{uT}{u+v},\qquad d(h,V)=\frac{vT}{u+v}.
\]
The upper bound through $h$ meets the lower bound. The proof
only requires that $2d(m,q)=T$ and that some free $h$ give a route
of length $T$. The flat trapezoid supplies both identities.
\end{proof}

\section{What remains open}\label{sec:end}

There are two distinct questions. First, for three control sites,
can a free point in a same-scale extension be strictly closer to
an original site $x$ than the free set in the original closed
spectral hull? A strict improvement would refute the detour
formula in that hull already for $K=V=x$. Metric projection
onto the hull cannot increase wire distances, as used for graph
tensors in \cite[Theorem~3.19]{Z}. To apply that argument here
one would also have to control the width of a shared label.
Preservation of freeness under projection would suffice. Failure
at one projected point would still allow another free point to
attain the same distance.

Second, even for two control sites with the free segment identified,
the two individual minima in $M_K+M_V$ can occur at different
points. Proposition~\ref{prop:mid} detects their separation in the
flat example. Whether the bound can always be raised to the full
detour for arbitrary ends in a general spectral space remains open.

\subsection*{Proof checks and use of AI}
The following local checks cover parts of the argument.
\texttt{CubeMatching.lean} checks the two block contributions in
\eqref{eq:flip} entry by entry over a field. Given the bijections
from word positions to letter occurrences, it constructs the block
permutation and proves recovery of the two arrays of letters.
\texttt{TwoSites.lean} deduces the segment condition and the
stability estimate from the specified copositive, metric and price
inequalities. \texttt{TwoSitesFollowup.lean} checks the numerical
mesh limit, the equalities forced by the three wire bounds and the
trapezoid calculation given the comparison and routing bounds.
The finite examples in \texttt{check.py} test the
block maps, the occurrence matching and the direct-sum indexing.
These checks leave the spectral extension, tensor restrictions,
selection and limiting arguments in prose.
The Python script is included as \texttt{anc/check.py} in the source
archive. The three Lean files and build instructions are available on
\href{https://github.com/giuliohome/hidden-permutation-hub/tree/18d96bdeb19ad7888b506cec5cb2a1908d864281/free-copies/lean}{GitHub at commit \texttt{18d96bdeb19a}}.

Giulio Chessa chose the research question, directed the project and
contributed to the writing and revision of the manuscript. The manuscript
combines human-written and AI-generated text developed over several rounds
of drafting and revision, with AI assistance in preparing the English text.

OpenAI Codex (GPT-6.3 Astra) contributed to the mathematical arguments,
drafting and revision, and prepared the Python and Lean checks. Claude Fable
5.2 (Max) reviewed the preliminary notes, compared the construction with Liu
and Le Blanc, and read the first full draft in one pass. It suggested the
single-product argument in Remark~13 and flagged three uses of external
results for verification. Codex checked the relevant statements against the
sources and expanded the arguments in this revision. The proofs of the
imported results have not been independently verified here. No independent
human expert review or exhaustive priority search is claimed.

\end{document}